\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{6A467B}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Crossings under a height cap},pdfauthor={Jaden Wong},pdfsubject={Uniform pairings with bounded numbers of open chords}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\E}{\mathbb E}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Enumerative combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Crossings under a height cap\par}
\vspace{.55em}
\noindent{\Large Uniform pairings with bounded numbers of open chords\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A15}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Read a pairing of ordered points from left to right and record the greatest number of simultaneously open chords. Conditional on this exact height, we determine all possible crossing counts and the first two coefficients at the upper end of their distribution. A dynamic count gives conditional modes, means and the proportions of pairings at each height for sixteen through twenty-four chords.
\end{abstract}
\section{Open chords}
A pairing partitions $1,\ldots,2n$ into two-element blocks. Draw an arc from the smaller to the larger member of each block. A crossing is a pair of blocks whose endpoints alternate. An arc is open at a cut if it has exactly one endpoint to the left of the cut. Let $h$ be the maximum number open at any cut and let $C$ be the number of crossings. All point labels and their order are fixed.

The opening and closing description of chord systems appears in the path treatment of \cite{ref}. Replace a left endpoint by $U$ and a right endpoint by $D$. This gives a path from zero back to zero with nonnegative heights. Conversely every such path can be filled by choosing an open arc at each down step. At a descent from level $j$ order the pending left endpoints from earliest to latest. Choosing the $i$th closes an arc that crosses precisely the $j-i$ later pending arcs among those still open. Earlier pending arcs contain the closed arc. Each crossing is counted at its first closing endpoint.

\begin{lem}
For a fixed path with descent heights $j_1,\ldots,j_n$ its crossing polynomial is
\[
 \prod_{i=1}^n(1+q+\cdots+q^{j_i-1}).
\]
\end{lem}
\begin{proof}
Every possible rank sequence is legal because the number of pending arcs is fixed by the path. Conversely the ranks recover the pairing by keeping the pending list in order. At each step every contribution from zero to $j_i-1$ occurs at one rank. Multiplication counts the sums.
\end{proof}
In particular under uniform pairing conditional on this path the ranks are independent. If the conditioning only specifies height, the path itself has weight $\prod_i j_i$. Giving every path equal weight would change the distribution.

\section{The upper two coefficients}
\begin{thm}
For $1\le h\le n$ define
\[
 M=\binom h2+(n-h)(h-1).
\]
At exact height $h$ the possible crossing numbers are all integers from zero to $M$. A unique pairing attains $M$. For $h\ge2$ the number attaining $M-1$ is
\[
 n-1+\mathbf1_{\{h<n\}}(n-h+1).
\]
\end{thm}
\begin{proof}
Each level is entered from below as often as it is left downwards. Thus the degree of the product is the sum of the starting heights $x_i$ of successive up steps. They satisfy
\[
 x_1=0,\qquad 0\le x_i\le\min(i-1,h-1),\qquad x_{i+1}\le x_i+1.
\]
Conversely such a list specifies a path of height at most $h$ by taking $x_i+1-x_{i+1}$ descents between successive up steps and returning to zero at the end. Exact height requires an entry $h-1$.

The coordinatewise largest list gives the path $U^h(DU)^{n-h}D^h$, with degree $M$. Its product has positive coefficients throughout the interval because sums of integer intervals starting at zero have no gaps. Its top term has coefficient one and no other path reaches that degree.

To lose one crossing on this path choose one factor of positive degree to contribute one below its maximum. For $h\ge2$ only the last descent starts at one, leaving $n-1$ choices. Alternatively a path of degree $M-1$ must lower exactly one coordinate of the largest list by one. Lowering a coordinate followed by a rise makes the next rise too large. Each of the last $n-h+1$ entries can be lowered unless it is the sole occurrence of $h-1$, which happens when $h=n$. For every admissible change the new product contributes one highest term. These cases exhaust the count.
\end{proof}

\section{The finite distribution}
Let $F_j(u,h,c)$ count partial rank histories after $j$ endpoints with $u$ arcs pending, maximum $h$ so far and $c$ crossings already charged. Begin with one empty history. Since $(j+u)/2$ arcs have opened, a new opening is possible when $j+u<2n$. It takes the state to
\[
 (u+1,\max(h,u+1),c).
\]
A closing takes it to $(u-1,h,c+i)$ for each $0\le i<u$. Add the old multiplicity to every destination. The rank bijection proves that the final values $F_{2n}(0,h,c)$ count the desired pairings. At most $O(n^4)$ states are needed per layer and each has at most $n+1$ transitions.

There are $(2n-1)(2n-3)\cdots1$ pairings by choosing the partner of the least remaining point. A second check is $\E C=n(n-1)/6$. Indeed mark two uniformly chosen distinct chords. On their four endpoints the three possible matching patterns have equal weight by rearranging just the marked chords. Exactly one pattern crosses. Multiplying by $\binom n2$ gives the expectation. For $n=1$ the same formula follows directly.

At $h=1$ all arcs close immediately and there is no second highest nonnegative count. The corresponding table entry is zero. At $h=n$ every left endpoint precedes every right endpoint and the conditional polynomial is the product of the initial geometric sums of lengths one through $n$.

\section{A check at height two}
For $h=2$ every excursion has the form $U(UD)^sD$ for some $s\ge0$. If there are $r$ excursions, then $n-r$ descents start at height two and the others at height one. There are $\binom{n-1}{r-1}$ choices of the lengths. Consequently for $n\ge2$ the polynomial over all paths of exact height two is
\[
 \sum_{r=1}^{n-1}\binom{n-1}{r-1}(1+q)^{n-r}
 =(2+q)^{n-1}-1 .
\]
The removed constant corresponds to the alternating path of height one. Substituting one gives $3^{n-1}-1$ pairings. Differentiating before substitution gives conditional mean
\[
 \frac{(n-1)3^{n-2}}{3^{n-1}-1}.
\]
In particular, at sixteen chords the conditional mean rounds to five, compared with an unrestricted mean of forty. The coefficient at zero is $2^{n-1}-1$, since each allowed path admits exactly one filling in which the most recently opened arc closes first.

\lead{Verification.}
The attached \texttt{anc/check.py} regenerates the numerical tables using the Python standard library. Through six chords the program compares the joint counts with direct endpoint pairings. It checks both global identities and the top coefficients in every table. Lean 4.19.0 checked the rank and ceiling arithmetic twice. The main arguments and numerical tables are outside the formalization. OpenAI Codex generated the mathematics, manuscript and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{16 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&5.211e-18&0&0&1&0&0.000\\
2&7.477e-11&15&30&32767&5&5.000\\
3&2.891e-07&29&29&1313501&10&10.155\\
4&4.525e-05&42&28&5828185&15&15.194\\
5&1.272e-03&54&27&9246276&20&20.049\\
6&1.210e-02&65&26&8558854&24&24.694\\
7&5.403e-02&75&25&5685306&29&29.101\\
8&1.368e-01&84&24&2937932&33&33.253\\
9&2.201e-01&92&23&1215448&37&37.154\\
10&2.403e-01&99&22&404984&40&40.829\\
11&1.846e-01&105&21&107880&44&44.313\\
12&1.007e-01&110&20&22536&47&47.643\\
13&3.855e-02&114&19&3567&51&50.852\\
14&9.887e-03&117&18&403&54&53.967\\
15&1.533e-03&119&17&29&57&57.011\\
16&1.090e-04&120&15&1&60&60.000\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $40.0000$. The smaller mode is shown in a tie.
\clearpage\subsection*{17 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&1.579e-19&0&0&1&0&0.000\\
2&6.798e-12&16&32&65535&5&5.333\\
3&4.775e-08&31&31&3459042&11&10.859\\
4&1.122e-05&45&30&17998783&16&16.282\\
5&4.299e-04&58&29&31793724&21&21.518\\
6&5.277e-03&70&28&31945379&26&26.541\\
7&2.938e-02&81&27&22863861&31&31.324\\
8&9.082e-02&91&26&12776589&35&35.844\\
9&1.763e-01&100&25&5773812&40&40.099\\
10&2.320e-01&108&24&2133296&44&44.109\\
11&2.164e-01&115&23&643280&47&47.905\\
12&1.461e-01&121&22&156519&51&51.522\\
13&7.153e-02&126&21&30073&55&54.997\\
14&2.491e-02&130&20&4402&58&58.360\\
15&5.879e-03&133&19&462&61&61.635\\
16&8.458e-04&135&18&31&65&64.844\\
17&5.617e-05&136&16&1&68&68.000\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $45.3333$. The smaller mode is shown in a tie.
\clearpage\subsection*{18 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&4.512e-21&0&0&1&0&0.000\\
2&5.826e-13&17&34&131071&5&5.667\\
3&7.436e-09&33&33&9096393&11&11.562\\
4&2.619e-06&48&32&55342617&17&17.372\\
5&1.367e-04&62&31&108548332&23&22.995\\
6&2.159e-03&75&30&117939506&28&28.400\\
7&1.493e-02&87&29&90420110&33&33.562\\
8&5.600e-02&98&28&54190390&38&38.457\\
9&1.302e-01&108&27&26457508&43&43.076\\
10&2.040e-01&117&26&10683684&47&47.433\\
11&2.270e-01&125&25&3576375&51&51.554\\
12&1.849e-01&132&24&986391&55&55.473\\
13&1.114e-01&138&23&221067&59&59.227\\
14&4.948e-02&143&22&39339&62&62.849\\
15&1.582e-02&147&21&5357&66&66.367\\
16&3.456e-03&150&20&525&70&69.803\\
17&4.638e-04&152&19&33&73&73.176\\
18&2.889e-05&153&17&1&76&76.500\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $51.0000$. The smaller mode is shown in a tie.
\clearpage\subsection*{19 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&1.219e-22&0&0&1&0&0.000\\
2&4.724e-14&18&36&262143&6&6.000\\
3&1.095e-09&35&35&23895673&12&12.266\\
4&5.784e-07&51&34&169552428&18&18.465\\
5&4.102e-05&66&33&368400045&24&24.476\\
6&8.320e-04&80&32&431530926&30&30.268\\
7&7.123e-03&93&31&352754930&35&35.813\\
8&3.230e-02&105&30&225253075&41&41.088\\
9&8.936e-02&116&29&117789057&46&46.080\\
10&1.653e-01&126&28&51401251&50&50.794\\
11&2.168e-01&135&27&18822825&55&55.253\\
12&2.091e-01&143&26&5770224&59&59.488\\
13&1.512e-01&150&25&1467864&63&63.535\\
14&8.234e-02&156&24&305102&67&67.428\\
15&3.347e-02&161&23&50578&71&71.199\\
16&9.887e-03&165&22&6440&75&74.873\\
17&2.012e-03&168&21&592&78&78.471\\
18&2.529e-04&170&20&35&82&82.009\\
19&1.483e-05&171&18&1&85&85.500\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $57.0000$. The smaller mode is shown in a tie.
\clearpage\subsection*{20 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&3.127e-24&0&0&1&0&0.000\\
2&3.634e-15&19&38&524287&6&6.333\\
3&1.530e-10&37&37&62721698&13&12.970\\
4&1.211e-07&54&36&517884748&19&19.558\\
5&1.167e-05&70&35&1244027317&26&25.963\\
6&3.033e-04&85&34&1567159901&32&32.144\\
7&3.207e-03&99&33&1360882980&38&38.077\\
8&1.752e-02&112&32&921000186&43&43.737\\
9&5.741e-02&124&31&512231849&49&49.107\\
10&1.245e-01&135&30&239414383&54&54.188\\
11&1.907e-01&145&29&94817125&58&58.996\\
12&2.151e-01&154&28&31831137&63&63.559\\
13&1.832e-01&162&27&9011054&67&67.912\\
14&1.192e-01&169&26&2128646&72&72.090\\
15&5.923e-02&175&25&412698&76&76.126\\
16&2.220e-02&180&24&64050&80&80.048\\
17&6.097e-03&184&23&7659&84&83.879\\
18&1.161e-03&187&22&663&87&87.639\\
19&1.373e-04&189&21&37&91&91.342\\
20&7.607e-06&190&19&1&95&95.000\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $63.3333$. The smaller mode is shown in a tie.
\clearpage\subsection*{21 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&7.626e-26&0&0&1&0&0.000\\
2&2.659e-16&20&40&1048575&6&6.667\\
3&2.034e-11&39&39&164531565&13&13.674\\
4&2.412e-08&57&38&1577812060&20&20.652\\
5&3.153e-06&74&37&4182854728&27&27.453\\
6&1.049e-04&90&36&5655480303&34&34.027\\
7&1.367e-03&105&35&5201391077&40&40.351\\
8&8.973e-03&119&34&3714710824&46&46.399\\
9&3.471e-02&132&33&2184870646&52&52.154\\
10&8.787e-02&144&32&1085877703&57&57.609\\
11&1.561e-01&155&31&460879770&62&62.777\\
12&2.038e-01&165&30&167490453&67&67.680\\
13&2.017e-01&174&29&51981891&72&72.352\\
14&1.538e-01&182&28&13681044&76&76.827\\
15&9.103e-02&189&27&3018092&81&81.140\\
16&4.161e-02&195&26&548457&85&85.320\\
17&1.448e-02&200&25&80031&89&89.395\\
18&3.715e-03&204&24&9022&93&93.385\\
19&6.648e-04&207&23&738&97&97.307\\
20&7.421e-05&209&22&39&101&101.175\\
21&3.896e-06&210&20&1&105&105.000\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $70.0000$. The smaller mode is shown in a tie.
\clearpage\subsection*{22 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&1.773e-27&0&0&1&0&0.000\\
2&1.855e-17&21&42&2097151&7&7.000\\
3&2.578e-12&41&41&431397285&14&14.378\\
4&4.580e-09&60&40&4796682165&21&21.748\\
5&8.119e-07&78&39&14012220027&29&28.946\\
6&3.454e-05&95&38&20299352107&36&35.916\\
7&5.541e-04&111&37&19724548877&42&42.634\\
8&4.359e-03&126&36&14812754293&49&49.075\\
9&1.985e-02&140&35&9170250565&55&55.218\\
10&5.839e-02&153&34&4817505085&61&61.055\\
11&1.196e-01&165&33&2175127695&66&66.591\\
12&1.796e-01&176&32&847842567&71&71.845\\
13&2.044e-01&186&31&285135279&76&76.849\\
14&1.803e-01&195&30&82362071&81&81.634\\
15&1.246e-01&203&29&20265685&86&86.235\\
16&6.766e-02&210&28&4195037&90&90.685\\
17&2.865e-02&216&27&717541&95&95.013\\
18&9.297e-03&221&26&98813&99&99.241\\
19&2.240e-03&225&25&10537&103&103.389\\
20&3.780e-04&228&24&817&107&107.474\\
21&3.996e-05&230&23&41&111&111.508\\
22&1.993e-06&231&21&1&115&115.500\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $77.0000$. The smaller mode is shown in a tie.
\clearpage\subsection*{23 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&3.941e-29&0&0&1&0&0.000\\
2&1.237e-18&22&44&4194303&7&7.333\\
3&3.122e-13&43&43&1130708866&15&15.083\\
4&8.310e-10&63&42&14555626635&23&22.843\\
5&1.997e-07&82&41&46789129817&30&30.441\\
6&1.085e-05&100&40&72522832282&37&37.811\\
7&2.140e-04&117&39&74300429926&44&44.926\\
8&2.014e-03&133&38&58500857880&51&51.762\\
9&1.077e-02&148&37&37970054320&58&58.298\\
10&3.672e-02&162&36&20980377935&64&64.521\\
11&8.639e-02&175&35&10015603001&70&70.433\\
12&1.482e-01&187&34&4155948108&75&76.049\\
13&1.926e-01&198&33&1500475196&81&81.395\\
14&1.944e-01&208&32&470125106&86&86.502\\
15&1.548e-01&217&31&127088478&91&91.404\\
16&9.788e-02&225&30&29373300&96&96.136\\
17&4.910e-02&232&29&5728932&100&100.727\\
18&1.936e-02&238&28&925704&105&105.202\\
19&5.892e-03&243&27&120704&109&109.586\\
20&1.337e-03&247&26&12212&114&113.894\\
21&2.136e-04&250&25&900&118&118.142\\
22&2.144e-05&252&24&43&122&122.341\\
23&1.019e-06&253&22&1&126&126.500\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $84.3333$. The smaller mode is shown in a tie.
\clearpage\subsection*{24 chords}
The share column is the probability of exact height $h$. The two counts refer to the second highest crossing number and to zero crossings. The mode and mean condition on exact height.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$h$&share&$M$&at $M-1$&at zero&mode&mean\\\midrule
1&8.385e-31&0&0&1&0&0.000\\
2&7.894e-20&23&46&8388607&7&7.667\\
3&3.620e-14&45&45&2962826465&16&15.787\\
4&1.443e-10&66&44&44100374341&24&23.939\\
5&4.700e-08&86&43&155798575851&32&31.938\\
6&3.260e-06&105&42&258054207727&39&39.710\\
7&7.892e-05&123&41&278279597781&47&47.225\\
8&8.881e-04&140&40&229151753951&54&54.459\\
9&5.566e-03&156&39&155415748396&61&61.391\\
10&2.193e-02&171&38&89946293430&67&68.006\\
11&5.907e-02&185&37&45167531146&74&74.301\\
12&1.153e-01&198&36&19827974412&80&80.287\\
13&1.700e-01&210&35&7627023606&85&85.986\\
14&1.948e-01&221&34&2567813886&91&91.426\\
15&1.768e-01&231&33&753675362&96&96.642\\
16&1.283e-01&240&32&191564010&101&101.666\\
17&7.481e-02&248&31&41756868&106&106.531\\
18&3.489e-02&255&30&7701044&111&111.264\\
19&1.288e-02&261&29&1179324&115&115.890\\
20&3.689e-03&266&28&146028&120&120.430\\
21&7.916e-04&270&27&14055&125&124.898\\
22&1.200e-04&273&26&987&129&129.309\\
23&1.147e-05&275&25&45&134&133.674\\
24&5.203e-07&276&23&1&138&138.000\\
\bottomrule\end{tabular}\end{center}
\lead{Unconditional comparison.} Across all heights the mean number of crossings is $92.0000$. The smaller mode is shown in a tie.

\end{document}